\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[a4paper,margin=2.4cm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[dvipsnames]{xcolor}
\usepackage{titlesec}
\usepackage{fancyhdr}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[most]{tcolorbox}
\usepackage[colorlinks=true,linkcolor=NoteNavy,citecolor=NoteNavy,urlcolor=NoteNavy]{hyperref}

\definecolor{NoteNavy}{HTML}{1B2A4A}
\definecolor{NoteGold}{HTML}{B8860B}
\definecolor{NoteGrey}{HTML}{F3F4F7}

\titleformat{\section}{\large\bfseries\color{NoteNavy}}{\thesection.}{0.6em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{NoteNavy}}{\thesubsection.}{0.5em}{}
\titlespacing*{\section}{0pt}{14pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt}{4pt}

\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Imm}{\operatorname{Im}}

\newcommand{\T}{\mathcal{T}}

\begin{document}

\thispagestyle{empty}
\begin{tcolorbox}[colback=NoteNavy,colframe=NoteNavy,arc=0pt,boxrule=0pt,left=10pt,right=10pt,top=8pt,bottom=8pt]
\color{white}\small\textsc{Verification note} \hfill Analytic number theory \textperiodcentered\ de Bruijn--Newman flow
\end{tcolorbox}

\vspace{4pt}
{\LARGE\bfseries\color{NoteNavy} On the passage from polynomial heat flows to entire functions in the determination of the Davenport--Heilbronn de~Bruijn--Newman constant\par}
\vspace{6pt}
{\large A scoped verification of Theorem~8.4 of D.~J.~Raymond\par}
\vspace{10pt}
{\large\bfseries Pedro J.~Caceres\par}
\vspace{2pt}
{\small Universidad Europea de Valencia, Spain \textperiodcentered\ pedrocaceres.ai\\
pedrojesus.caceres@universidadeuropea.es \textperiodcentered\ ORCID 0000-0002-6540-8993\par}
\vspace{4pt}
{\small Version 1.0 \textperiodcentered\ 30 December 2026\par}
\vspace{10pt}

\begin{tcolorbox}[colback=NoteGrey,colframe=NoteGold,arc=0pt,boxrule=0.6pt,leftrule=3pt,left=10pt,right=10pt]
\textbf{\color{NoteNavy}Abstract.}
D.~J.~Raymond has identified the de Bruijn--Newman constant of the classical Davenport--Heilbronn function with the time $t^\ast=0.2306073618964546\ldots$ at which one isolated quartet of zeros collides on the real axis. The global part of that argument rests on a marked-quartet contraction theorem for the entire heat flow (Theorem~8.4 of his paper), which is proved by evolving full polynomial approximations and passing to a limit. At the author's request I checked this passage. This note records the check in full: the uniform growth bound for the approximants, the exact form and sign of the force exerted by a marked pair, the collision expansion through heat polynomials, the uniform separation and the error $\eta_n\to0$, the Dini bookkeeping that gives the constant $16D_0^2\eta_n/\delta^4$, the fixed-time Rouch\'e argument, and the restart at the contraction time. Every algebraic identity in the step was confirmed by an exact symbolic computation. I find the passage correct and list three clarifications, which the author adopted in version~1.1.0 of his paper. The note checks one step of the proof; it does not replay the numerical certificates or the analytic tail.
\end{tcolorbox}


\section{Introduction and scope}

Let $\chi$ be the primitive odd Dirichlet character modulo $5$ with $\chi(2)=i$, and let
\[
\kappa_0=\frac{\sqrt{10-2\sqrt5}-2}{\sqrt5-1},\qquad
D(s)=\frac{1-i\kappa_0}{2}\,L(s,\chi)+\frac{1+i\kappa_0}{2}\,L(s,\bar\chi)
\]
be the Davenport--Heilbronn function \cite{DH36}. It satisfies a Riemann-type functional equation but has no Euler product, and it has zeros off the critical line \cite{BG11}. Raymond \cite{Ray1} completes it, writes $C\bigl((1+iz)/2\bigr)=\int_0^\infty\Phi(u)\cos(zu)\,du$, and studies the heat family
\begin{equation}\label{eq:heat}
H_t(z)=\int_0^\infty e^{tu^2}\Phi(u)\cos(zu)\,du,\qquad \partial_tH_t=-\partial_z^2H_t .
\end{equation}
This is the classical setting of de~Bruijn and Newman \cite{dB50,Ne76}. The de Bruijn--Newman constant $\Lambda_{DH}$ is the infimum of the real $t$ for which $H_t$ has only real zeros. Raymond's main theorem \cite[Thm.~2.2]{Ray1} identifies $\Lambda_{DH}$ with the time $t^\ast$ of a certified nondegenerate double zero near $x^\ast\approx480.69$,
\[
0.230607361896454609860659507485<\Lambda_{DH}<0.230607361896454609860659507486 .
\]

The proof has a local part (the collision, certified in interval arithmetic), a global census at $t_0=21/100$ (every unmarked zero lies in $|\Imm z|<1/5$), and a dynamical part that turns the census into a last-collision statement. The dynamical part is Theorem~8.4 of \cite{Ray1}: a strip-contraction theorem in which four \emph{marked} zeros are allowed to stay away from the real axis while all other zeros contract. Its proof works with polynomials and passes to the entire function.

\paragraph{What this note covers.} In December 2026 the author asked me to check whether the passage from the finite polynomial flows to the full heat flow justifies the strip contraction for the unmarked zeros \cite[pp.~34--35]{Ray1}. This note gives that check in full, with the computations behind each step. The author incorporated the clarifications in version~1.1.0 of the paper \cite{Ray2}, where the check is acknowledged, and Tao's catalogue of constants records it as a scoped review of that step \cite{Tao21c}.

\paragraph{What it does not cover.} I did not replay the interval-arithmetic certificates (Sections~3, 6 and~7 of \cite{Ray1}), the approximate functional equation and its tail estimates (Sections~5--6), or the finite argument-principle computations. Those parts determine the census used as a hypothesis below.

\section{Setting and statement}

For an entire function $f$ of finite order less than two, define the Gaussian flow
\begin{equation}\label{eq:T}
\T_\tau f(z)=\frac1{\sqrt\pi}\int_{\R}e^{-v^2}f\bigl(z+2i\sqrt\tau\,v\bigr)\,dv,\qquad\tau\ge0 .
\end{equation}
For a polynomial $p$, expanding $p(z+2i\sqrt\tau v)$ in powers of $v$ and using $\pi^{-1/2}\int v^{2j}e^{-v^2}dv=(2j)!/(4^jj!)$ gives
\[
\T_\tau p=\sum_{j\ge0}\frac{(-\tau)^j}{j!}\,p^{(2j)}=e^{-\tau\partial_z^2}p ,
\]
so $\T_\tau$ is the forward flow of $\partial_tH=-\partial_z^2H$. At a simple zero $z_j(t)$ of a polynomial flow, differentiating $p(t,z_j(t))=0$ gives
\begin{equation}\label{eq:velocity}
\dot z_j=\frac{p_{zz}}{p_z}(t,z_j)=2\sum_{k\ne j}\frac1{z_j-z_k}.
\end{equation}

\begin{theorem}[Marked-quartet contraction, {\cite[Thm.~8.4]{Ray1}}]\label{thm:84}
Let $f$ be a nonzero real even entire function of order less than two, and put $H(t_0+\tau,\cdot)=\T_\tau f$, never identically zero. Let $B\ge0$ and $S=t_0+B^2/2<T$. Assume:
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=*]
\item for $t\in[t_0,T)$ four distinct simple zeros form a continued quartet $\pm a(t)\pm ib(t)$ with $a,b>0$ continuous, $a(t)$ convergent and $b(t)\to0$ as $t\uparrow T$;
\item every other zero at time $t_0$ lies in $|\Imm z|\le B$;
\item for $t\in[t_0,S]$ every other zero lies outside the open disks $|z\mp a(t)|<b(t)$.
\end{enumerate}
Then every unmarked zero satisfies $|\Imm z|^2\le\max\{B^2-2(t-t_0),0\}$ on $[t_0,S]$, all unmarked zeros are real on $[S,T)$, and every zero is real for $t\ge T$.
\end{theorem}

For Davenport--Heilbronn, \cite{Ray1} takes $t_0=21/100$, $B=1/5$, $S=23/100$ and $T=t^\ast$; hypothesis (H2) is the global census and (H1), (H3) come from the local certificates.

\section{The checks}

\subsection{Uniform growth of the approximants}

Since $f$ is even of order $\rho<2$, its Hadamard factorization pairs $\pm\rho_j$ and has no linear exponential factor:
\[
f(z)=c_0\,z^{2m}\prod_j\Bigl(1-\frac{z^2}{\rho_j^2}\Bigr),
\]
a genus-zero product in $z^2$. Let $p_n$ be partial products containing whole symmetry orbits. Fix $p\in(\max\{\rho,0\},2)$ and let $\nu(u)$ count the pairs with $|\rho_j|\le u$, so that $\nu(u)\le Cu^p$ for all $u>0$. Then
\begin{align*}
\log\prod_j\Bigl(1+\frac{r^2}{|\rho_j|^2}\Bigr)&=\int_0^\infty\log\Bigl(1+\frac{r^2}{u^2}\Bigr)d\nu(u)
=\int_0^\infty\nu(u)\,\frac{2r^2}{u(u^2+r^2)}\,du\\
&\le 2C\,r^p\!\int_0^\infty\frac{v^{p-1}}{1+v^2}\,dv=\frac{\pi C}{\sin(\pi p/2)}\,r^p,
\end{align*}
after integrating by parts and substituting $u=rv$. The integral is finite exactly because $0<p<2$. Hence, with $C'$ independent of $n$,
\begin{equation}\label{eq:growth}
|p_n(z)|\le C'\exp\bigl(C'|z|^p\bigr)\qquad(z\in\C,\ n\ge1).
\end{equation}
In \eqref{eq:T}, $|z+2i\sqrt\tau v|^p\le C_p(|z|^p+\tau^{p/2}|v|^p)$, so for $z$ in a compact set and $\tau$ bounded the integrands are dominated by $C''\exp(-v^2+C''|v|^p)$, which is integrable because $p<2$. Dominated convergence gives
\[
\T_\tau p_n\longrightarrow\T_\tau f\quad\text{locally uniformly in }z,\ \text{uniformly for }\tau\text{ in bounded intervals.}
\]
The same majorant shows that $\T_\tau f$ has order at most $p<2$ and, by Fubini and an orthogonal change of variables, that $\T_\sigma\T_\tau=\T_{\sigma+\tau}$. These are the statements of \cite[Lemma~8.1]{Ray1}; I find them correct, with the explicit constant above.

\subsection{The force of a marked pair}

Let $z=x+iy$ with $y>0$ be an unmarked zero and let $a\pm ib$ be a marked pair. By \eqref{eq:velocity} the pair contributes
\[
2\,\Imm\Bigl[\frac1{z-(a+ib)}+\frac1{z-(a-ib)}\Bigr]
=-2\Bigl[\frac{y-b}{D_-}+\frac{y+b}{D_+}\Bigr],\qquad D_\pm=(x-a)^2+(y\pm b)^2,
\]
to $\Imm\dot z$. Writing $X=(x-a)^2$, the numerator over $D_-D_+$ is
$(y-b)\bigl(X+(y+b)^2\bigr)+(y+b)\bigl(X+(y-b)^2\bigr)=2yX+2y(y^2-b^2)$, so
\begin{equation}\label{eq:force}
\Imm\dot z\Big|_{\text{pair }a\pm ib}=-\,\frac{4y\,\bigl[(x-a)^2+y^2-b^2\bigr]}{D_-\,D_+}.
\end{equation}
This is \cite[(8.9)]{Ray1}. It is $\le0$ exactly when $(x-a)^2+y^2\ge b^2$, that is, when $z$ lies outside the open disk $|z-a|<b$. That disk is centred on the real axis and passes through $a\pm ib$, so hypothesis (H3) is precisely the condition that makes the marked force nonpositive. The second pair $-a\pm ib$ gives the same formula with $a$ replaced by $-a$.

For a highest unmarked zero, every other unmarked zero $c+id$ has $d\le y$ and contributes $-2(y-d)/|z-(c+id)|^2\le0$, while its own conjugate contributes $2\Imm\,(2iy)^{-1}=-1/y$. So, for a polynomial with exact circle exclusion, the squared height of the highest unmarked zero decreases at rate at least $2$.

\subsection{Collisions and heat polynomials}

At a collision the velocity formula is unavailable, and the argument uses an expansion. Write $p(u,z)=(z-w)^mG(z)$ with $G(w)\ne0$ and $g=G'(w)/G(w)$. With $z-w=\sqrt h\,X$ one has $h\,\partial_z^2=\partial_X^2$, so $e^{-h\partial_z^2}(z-w)^k=h^{k/2}h_k(X)$ with the heat polynomials
\[
h_k(X)=e^{-\partial_X^2}X^k,\qquad h_k(X)=(-2)^ke^{X^2/4}\frac{d^k}{dX^k}e^{-X^2/4}.
\]
Expanding $G$ about $w$ and dividing by $G(w)h^{m/2}$, the roots near $w$ solve
\[
h_m(X)+\sqrt h\,g\,h_{m+1}(X)+O(h)=0 .
\]
The polynomials $h_k$ satisfy
\begin{equation}\label{eq:hermite}
h_m'=m\,h_{m-1},\qquad h_{m+1}=X\,h_m-2m\,h_{m-1},
\end{equation}
the second from the commutator $[e^{-\partial^2},X]=-2\partial e^{-\partial^2}$. They are orthogonal for the weight $e^{-X^2/4}$ (Rodrigues' formula and integration by parts), hence have $m$ simple real roots $\xi_1,\dots,\xi_m$. By the implicit function theorem each root moves to $\xi_j+\sqrt h\,\delta_j$ with
\[
\delta_j=-\frac{g\,h_{m+1}(\xi_j)}{h_m'(\xi_j)}=-\frac{g\,(-2m\,h_{m-1}(\xi_j))}{m\,h_{m-1}(\xi_j)}=2g,
\]
using \eqref{eq:hermite} and $h_m(\xi_j)=0$. Equivalently, $h_m$ divides $h_{m+1}+2h_m'=Xh_m$. Therefore
\begin{equation}\label{eq:collision}
z_j(u+h)=w+\sqrt h\,\xi_j+2g\,h+O(h^{3/2}),
\end{equation}
which is \cite[(8.7)]{Ray1}. Since $\xi_j$ and $\sqrt h$ are real, every branch leaving a nonreal collision has right imaginary derivative $2\Imm g$; the conjugate cluster of multiplicity $m$ contributes $-m/y$ to it, so the Dini bound of the previous subsection holds at multiple zeros too, with $-m/y$ in place of $-1/y$. At a real collision the scaled equation has real coefficients, so no nonreal roots are emitted. Together with the finiteness of collision times (the discriminant is a nonzero polynomial in $t$), this gives that the nonreal-root count of a polynomial flow never increases.

\subsection{Uniform separation and the error \texorpdfstring{$\eta_n$}{eta n}}

On the compact interval $I=[t_0,S]$ the marked zeros of $H$ are simple and pairwise separated. By compactness there is a common radius $r_0>0$ such that the four disks of radius $r_0$ about them are disjoint, each contains exactly one zero of $H(t,\cdot)$, and $|H|$ is bounded below on their boundaries uniformly in $t\in I$. By the uniform convergence of \S3.1 and Hurwitz's theorem, for large $n$ each disk contains exactly one zero of $p_n(t,\cdot)$; reality and evenness make these four zeros a quartet $\pm a_n(t)\pm ib_n(t)$ converging uniformly to the true one on $I$. Every unmarked polynomial zero then lies at distance at least $\delta:=r_0$ from every marked polynomial zero.

The true exclusion (H3) may hold with equality, so the polynomials need a small error. Define
\[
\eta_n=\sup_{t\in I}\ \sup_{z}\ \max_\pm\Bigl(-\bigl[(x\mp a_n(t))^2+y^2-b_n(t)^2\bigr]\Bigr)^+,
\]
the supremum over unmarked zeros $z=x+iy$ of $p_n(t,\cdot)$. Outside a fixed large disk the bracket is positive, because $a_n,b_n$ are uniformly bounded. If $\eta_n\not\to0$, a subsequence gives $t_n\to t$ and zeros $z_n\to z$ with a fixed negative violation; joint uniform convergence in $(t,z)$ gives $H(t,z)=0$; the separation $\delta$ makes $z$ unmarked; and the limit violates (H3). So $\eta_n\to0$. This is \cite[(8.10)]{Ray1}, and the argument is complete as written.

\subsection{The Dini bookkeeping}

Let $q_n(t)$ be the maximum of $0$ and the squared heights of the unmarked zeros of $p_n(t,\cdot)$; it is continuous because the root multiset is continuous and the marked quartet is separated. Initially all zeros of $p_n$ are zeros of $f$, so ordinary polynomial strip contraction bounds every height by $D_0=\max\{B,b(t_0)\}$.

At an unmarked zero with $y>0$, the bracket in \eqref{eq:force} is at least $-\eta_n$, and $D_\mp=|z-(a\pm ib)|^2\ge\delta^2$. Each marked pair therefore contributes at most $4y\,\eta_n/\delta^4$ to $\Imm\dot z$. The factor $y$ must be kept here: it is what turns the velocity bound into a bound on the squared height. With two marked pairs and the conjugate term,
\[
\Imm\dot z\le-\frac1y+2\cdot\frac{4y\,\eta_n}{\delta^4},\qquad
\frac{d}{dt}y^2=2y\,\Imm\dot z\le-2+\frac{16\,y^2\eta_n}{\delta^4}\le-2+\varepsilon_n,\quad
\varepsilon_n=\frac{16D_0^2\eta_n}{\delta^4}.
\]
This is the constant in \cite[(8.11)]{Ray1}. Hence $D^+q_n\le-2+\varepsilon_n$ whenever $q_n>0$, including at multiple roots (\S3.3) and at a change of the highest root (finite-maximum rule). When $q_n=0$ the only nonreal roots are the four marked ones, which stay nonreal on $I$ because $b_n\to b>0$ uniformly there; since the nonreal count cannot increase, $q_n$ cannot leave $0$. Dini comparison gives
\[
q_n(t)\le\max\bigl\{B^2-(2-\varepsilon_n)(t-t_0),0\bigr\}\qquad(t\in I).
\]

\subsection{Passage to the entire function}

Suppose an unmarked zero $z$ of $H(t,\cdot)$, $t\in I$, had $|\Imm z|^2>\max\{B^2-2(t-t_0),0\}$. Take a small disk about $z$ that stays in that region and avoids the marked quartet. By Hurwitz's theorem, for large $n$ it contains an unmarked zero of $p_n(t,\cdot)$, whose squared height exceeds $\max\{B^2-(2-\varepsilon_n)(t-t_0),0\}$ once $\varepsilon_n$ is small. This contradicts the last display. Hence
\[
|\Imm z|^2\le\max\{B^2-2(t-t_0),0\}\quad\text{for every unmarked zero of }H(t,\cdot),\ t\in[t_0,S].
\]
The argument works with violations at a fixed time and never assumes that $H$ has a highest unmarked zero, which an entire function need not have. This is the point at which strip-contraction arguments for entire functions most often have a gap, and here it is closed.

\subsection{The restart at \texorpdfstring{$S$}{S} and the landing at \texorpdfstring{$T$}{T}}

At $t=S$ the bound forces all unmarked zeros onto the real axis. New truncations of $H(S,\cdot)$ that keep the marked quartet have exactly four nonreal roots; their flows converge to $H$ by \S3.1 and the semigroup property, and their nonreal count never increases. If $H(t,\cdot)$ had more than four nonreal zeros at some $t\ge S$, disjoint small disks away from the axis would detect them, and Hurwitz would give the same excess for the polynomials. So $H$ has at most four nonreal zeros for $t\ge S$, and for $S\le t<T$ the quartet supplies all four. A nonreal zero at $T$ would persist in a small disk away from the axis for times just below $T$; the marked zeros tend to the real points $\pm\lim a(t)$ and cannot supply it. So every zero is real at $T$, and ordinary contraction with $D=0$ keeps them real afterwards.

\subsection{The application to Davenport--Heilbronn}

Two facts in \cite[\S8.5]{Ray1} connect the theorem to the certificates, and I checked both.

\emph{The two-zero disk.} If a fixed disk with zero-free boundary contains exactly two zeros on a time interval, its power sums give a real monic quadratic $Q=z^2-A(t)z+B(t)$ with those zeros, and $H=QU$ with $U$ nonvanishing. At a double root $a$ at time $t_c$, $H_{zz}(t_c,a)=2U(t_c,a)$ and $H_t=Q_tU$ at $a$, so the heat equation gives $Q_t(t_c,a)=-2$. For $\Delta=A^2-4B$ and $A(t_c)=2a$,
\[
\Delta'(t_c)=4aA'(t_c)-4B'(t_c)=-4\,Q_t(t_c,a)=8 ,
\]
so every double-root time is a simple crossing from a nonreal pair to two real roots, and there is at most one \cite[(8.16)]{Ray1}.

\emph{Containment of the force disks.} If $a+ib$ is a marked root in the inner disk $|z-x_c|<r=7/20$, then by Cauchy--Schwarz
\[
|a-x_c|+b\le\sqrt2\sqrt{(a-x_c)^2+b^2}<\sqrt2\,r<R=\tfrac12,\qquad R^2-2r^2=\tfrac1{200}>0 ,
\]
so the moving disk $|z-a|<b$ lies inside the fixed outer disk $|z-x_c|<R$, which contains only the two marked zeros. This is how (H3) follows from the disk certificates. Finally $t_0+B^2/2=21/100+1/50=23/100<t^\ast$, as the theorem needs.

\section{Exact symbolic confirmation}

Every algebraic identity used above was confirmed by an exact computation in SymPy, with no floating-point step. Table~\ref{tab:checks} lists the checks.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llc@{}}
\toprule
Check & Identity & Result\\
\midrule
C1 & Marked-pair force \eqref{eq:force} & pass\\
C2 & $h_m'=mh_{m-1}$, $h_{m+1}=Xh_m-2mh_{m-1}$, $m$ simple real roots ($m\le10$) & pass\\
C3 & $h_m\mid h_{m+1}+2h_m'$ (drift $2g$ in \eqref{eq:collision}, $m\le12$) & pass\\
C4 & Discriminant slope $\Delta'(t_c)=8$ & pass\\
C5 & $\sqrt2\cdot7/20<1/2$ and $1/4-2(7/20)^2=1/200$ & pass\\
C6 & $2y\bigl(-1/y+8y\eta/\delta^4\bigr)=-2+16y^2\eta/\delta^4$ & pass\\
\bottomrule
\end{tabular}
\caption{Exact checks of the algebra in Theorem~\ref{thm:84} and its application.}\label{tab:checks}
\end{table}

A first version of check C3 compared the drift at each root of $h_m$ through SymPy's algebraic root objects and failed to simplify; the polynomial-division form above is exact and passes. The verification script is available on request from the author at pedrocaceres@pedrocaceres.ai.

\section{Clarifications proposed}

None of the following affects the validity of the argument; they make it easier to follow.
\begin{enumerate}[leftmargin=*]
\item State explicitly that the separation $\delta$ is the radius $r_0$ given by Hurwitz's theorem, uniform on the compact interval $[t_0,S]$ (\S3.4).
\item Note that the step ``zero cannot initiate a positive excursion'' uses $b_n(t)>0$ on $[t_0,S]$, which follows from the uniform convergence $b_n\to b$ (\S3.5).
\item Write out the factor $2$ from the two marked pairs $\pm a$, and keep the factor $y$ in the per-pair bound $4y\eta_n/\delta^4$, so that the constant $16D_0^2\eta_n/\delta^4$ can be traced directly (\S3.5).
\end{enumerate}
In his reply the author agreed with all three and added that the sentence before \cite[(8.11)]{Ray1} should retain the factor $y$ from \cite[(8.9)]{Ray1}. Version~1.1.0 of the paper \cite{Ray2} incorporates these clarifications without changing the enclosure or the computational certificates.

\section{Context}

Before the exact determination, the bounds $0.228<\Lambda_{DH}\le3.125$ were proved in Part~35 of the series \emph{Cross-Energy of Dirichlet Partial Sums} \cite{Cac35}, in the same heat normalisation; Raymond cites them for comparison \cite[\S1.1]{Ray1}. The exact value $t^\ast\approx0.2306$ lies above the lower bound $0.228$ by $1.1\%$ of $t^\ast$.

The constituents $L(s,\chi)$ and $L(s,\bar\chi)$ have Euler products, while their combination $D$ does not. Raymond's result fixes the heat time at which the combination becomes real-rooted; for the constituents individually, Remark~2.4 of \cite{Ray1} notes that critical-line results do not supply the global zero exclusion. This makes the Davenport--Heilbronn constant a quantitative control for any argument that is meant to use the Euler product.

\section*{Conclusion}

The passage from the polynomial heat flows to the entire flow in Theorem~8.4 of \cite{Ray1} is correct. The approximants are uniformly controlled, the marked force has the sign that the circle hypothesis requires, collisions are handled by the heat-polynomial expansion, the error $\eta_n$ tends to zero, and the limit is taken through fixed-time violations, so no highest zero of the entire function is needed. This verifies one step of the proof; the numerical certificates and the analytic tail on which the census depends are outside the scope of this note.

\section*{Acknowledgements and use of AI}
I thank D.~J.~Raymond for inviting the check and for his replies. Anthropic's Claude assisted with the symbolic verification and the typesetting of this note. The mathematical statements and conclusions are my own responsibility.


\end{document}